\documentclass[11pt]{article}
\usepackage[margin=1.06in]{geometry}
\usepackage{amsmath,amssymb,amsthm}
\usepackage[hidelinks]{hyperref}
\newtheorem{theorem}{Theorem}
\newcommand{\ordexp}{\mu}
\newcommand{\floor}[1]{\left\lfloor #1\right\rfloor}
\DeclareMathOperator{\lcm}{lcm}
\title{The irrationality exponent of the reciprocal\\ Fibonacci constant is less than \texorpdfstring{\(2.761839125\)}{2.761839125}}
\author{Ryan Matthew Casper}
\date{December 15, 2026}
\begin{document}
\maketitle
\begin{abstract}
In 2002, Matala-aho and Pr\'evost obtained an upper bound of about
\(2.8734\) for the irrationality exponent of the reciprocal Fibonacci constant.
We prove that the exponent of \(\sum_{j\ge1}1/F_j\) is less than \(2.761839125\).
Interpolating at rational points built from consecutive Fibonacci numbers
makes a block of initial terms in the remainder vanish. A finite list of
floor inequalities certifies that a quotient of Fibonacci factorials
clears the denominators while preserving enough decay.
A Lean formalization proves the exponent bound and the eventual lower
bound for rational approximation error, uniformly over all integer numerators.
\end{abstract}

\section{Introduction}
Let \(F_0=0,\ F_1=1\), and \(F_{j+2}=F_{j+1}+F_j\). Write
\(\xi=\sum_{j=1}^{\infty}1/F_j\). For an irrational real number \(x\), its
irrationality exponent \(\ordexp(x)\) is the supremum of the real \(w\) such
that \(|x-p/q|<q^{-w}\) for infinitely many reduced fractions \(p/q\) with
\(q>0\).

\begin{theorem}\label{thm:main}
The number \(\xi\) is irrational and \(\ordexp(\xi)<2.761839125\).
Moreover, for all sufficiently large positive integers \(q\) and every
\(p\in\mathbb Z\),
\[
  \left|\xi-\frac pq\right|>q^{-2.761839125}.
\]
\end{theorem}

Andr\'e-Jeannin proved irrationality in 1989 \cite{andre}.
Pr\'evost later used Pad\'e approximation to prove irrationality for a family of reciprocal recurrence series \cite{prevost}.
Matala-aho and Pr\'evost used diagonal Pad\'e approximants to Heine
series to obtain
\(\mu(\xi)\le 2\pi^2/(\pi^2-3)=2.8734127396\ldots\)
\cite[Theorem~1 and p.~291]{map}. Their bound applies to the full
series by taking \(r=s=t=1\) in their notation. Our bound lowers this
upper estimate by more than \(0.11157\).

We choose the interpolation polynomial so that the first \(6n\) terms
of the remainder vanish. The terms that survive are positive, giving
both an upper and a lower bound for the remainder. To make the linear
forms integral, we factor the Fibonacci factorials using the increments
in \(\operatorname{lcm}(F_1,\ldots,F_d)\) as \(d\) grows. The exponents in
the resulting products are floor sums.
The use of floor sums to obtain savings in related approximation
problems appears, for example, in Matala-aho, V\"a\"an\"anen and
Zudilin \cite[Section~3]{mvz}. In our previous work on rational-base
Lambert series \cite[Sections~2 and 4]{casperlambert}, residue counts
bound the multiplicities of cyclotomic factors. Here the floor sums
count the multiplicities of least-common-multiple increments in
Fibonacci factorials. Cook's treatment of Erd\H{o}s problem
1049 gives a related simple-pole interpolation and a quantitative
criterion for quadratic growth rates \cite{cook}. In our argument, the
multiplier cancels when we divide the absolute value of the coefficient
of \(\xi\) by the positive remainder.

\section{Rational interpolation}\label{sec:interpolation}
Throughout the proof \(n\) is a positive multiple of \(4\).
Put \(F_b!=\prod_{j=1}^b F_j\), with \(F_0!=1\), and define
\[
  \Delta(i,j)=F_{i+1}F_j-F_i F_{j+1},\quad
  H_j=F_j+F_{j+1},\quad t_j=F_{j+1}/H_j .
\]
The recurrence gives \(\Delta(i+1,j+1)=-\Delta(i,j)\), hence
\(\Delta(i,j)=(-1)^i F_{j-i}\) when \(j\ge i\). Antisymmetry gives
the values for \(i>j\). In particular, the \(t_j\) are distinct since
\(H_i H_j(t_i-t_j)=\Delta(i,j)\).

Let \(D_i(t)=F_{i+1}(1-t)-F_i t\) and \(U(t)=t^2-t(1-t)-(1-t)^2\).
Then \(H_jD_i(t_j)=\Delta(i,j)\) and \(H_j^2U(t_j)=(-1)^j\).
For the second identity, the quadratic expression
\(F_{j+1}^2-F_jF_{j+1}-F_j^2\) starts at \(1\) and changes sign
under each recurrence step. Put
\[
  N(j)=(-1)^{jn/2}\prod_{i=8n+1}^{14n}\Delta(i,j),\qquad
  w_k=\frac{F_{7n}!}{F_{6n}!}
      \frac{(-1)^k N(k)}{\displaystyle\prod_{\substack{0\le i\le 7n\\i\ne k}}\Delta(i,k)}
  \quad (0\le k\le 7n).
\]
The polynomial \(U(t)^{n/2}\prod_{i=8n+1}^{14n}D_i(t)\) has degree
at most \(7n\). Its value at \(t_j\) is \(N(j)/H_j^{7n}\). Applying
Lagrange interpolation at \(t_0,\ldots,t_{7n}\), we obtain for \(m>8n\)
\begin{equation}\label{eq:kernel}
  K_n(m):=\sum_{k=0}^{7n}\frac{w_k}{F_{m-k}}
   =\frac{F_{7n}!}{F_{6n}!}\frac{N(m)}{\displaystyle\prod_{i=0}^{7n}\Delta(i,m)} .
\end{equation}
Indeed, the Lagrange factor at node \(k\), evaluated at \(t_m\), is
\((H_k/H_m)^{7n}\prod_{i\ne k}\Delta(i,m)/\Delta(i,k)\). After cancelling
the powers of \(H\), the remaining factor \(1/\Delta(k,m)\) equals
\((-1)^k/F_{m-k}\).

The right side of \eqref{eq:kernel} is zero for \(8n<m\le14n\).
For \(m>14n\) its sign is
\((-1)^{mn/2+T_{14n}-T_{8n}-T_{7n}}\), where \(T_b=b(b+1)/2\).
The exponent is even because \(4\mid n\). Taking absolute values
in the definition of \(w_k\) gives
\begin{equation}\label{eq:weights}
  |w_k|=\frac{F_{14n-k}!F_{7n}!}
   {F_{6n}!F_{8n-k}!F_k!F_{7n-k}!}.
\end{equation}
Define
\[
  Q_n=\sum_{k=0}^{7n}w_k,\qquad
  P_n=\sum_{k=0}^{7n}w_k\sum_{j=1}^{8n-k}\frac1{F_j},\qquad
  R_n=Q_n\xi-P_n .
\]
The bounds \(\phi^{j-2}\le F_j\le \phi^{j-1}\) for \(j\ge1\), where
\(\phi=(1+\sqrt5)/2\), follow by induction from \(\phi^2=\phi+1\)
and the cases \(j=1,2\). Thus the series is absolutely convergent.
Shifting each tail by \(k\) and using the zero interval gives
\begin{equation}\label{eq:tail}
  R_n=\sum_{t\ge0}K_n(14n+1+t)>0 .
\end{equation}

\section{The sizes of the forms}\label{sec:rates}
For each Fibonacci factor with index \(j\), replacing
\(\log_\phi F_j\) by \(j\) incurs an error between \(1\) and \(2\).
For \(m=14n+1+t\), the index sum of the numerator of
\eqref{eq:kernel} minus the index sum of the denominator is
\[
  2T_{7n}-T_{6n}-T_{14n}+T_{8n}-(n+1)m
  =-49n^2-14n-1-(n+1)t .
\]
There are \(13n\) numerator factors and \(13n+1\) denominator factors.
It follows that
\[
  -49n^2-27n-(n+1)t
  \le \log_\phi K_n(14n+1+t)
  \le -49n^2-n+1-(n+1)t .
\]
Using the first term for the lower bound in \eqref{eq:tail}, and
\(\sum_{t\ge0}\phi^{-t}=\phi^2\) for the upper bound, we get
\begin{equation}\label{eq:rates}
  \phi^{-49n^2-27n}\le R_n\le \phi^{-49n^2-n+3}.
\end{equation}
For \eqref{eq:weights} the difference of the index sums is
\(48n^2+nk-k^2\), and each side has \(13n-k\) factors.
The error in this difference is at most \(13n-k\) in the
upper direction. Completing the square in \(k\) gives, in particular,
\begin{equation}\label{eq:qrate}
  |Q_n|\le (7n+1)\phi^{193n^2/4+21n}.
\end{equation}

\section{Clearing denominators with a finite certificate}\label{sec:certificate}
Write \(L_d=\lcm(F_1,\ldots,F_d)\), with \(L_0=1\), and \(V_d=L_d/L_{d-1}\).
The Fibonacci sequence satisfies \(\gcd(F_i,F_j)=F_{\gcd(i,j)}\).
This follows by the Euclidean algorithm from the addition formula
\(F_{a+b}=F_aF_{b+1}+F_{a-1}F_b\) for \(a\ge1\), together with
\(\gcd(F_a,F_{a-1})=1\). For each prime power dividing a Fibonacci
number, let \(d\) be the least positive index at which it divides \(F_d\).
The gcd identity implies that the prime power divides \(F_m\) exactly
when \(d\mid m\). Its contribution to the prime valuation of \(L_j\)
first occurs at \(j=d\). Comparing all prime valuations yields
\begin{equation}\label{eq:lcm}
  F_m=\prod_{d\mid m}V_d,\qquad
  F_b!=\prod_{d\ge1}V_d^{\floor{b/d}}\quad (m\ge1,\ b\ge0).
\end{equation}

Let \(P,M\) be two finite lists of integers at least \(21\), allowing
repetition. Set
\[
 D_n=\frac{\prod_{a\in P}F_{\floor{168n/a}}!}
           {\prod_{b\in M}F_{\floor{168n/b}}!},\qquad
 f_L(u)=\sum_{j\in L}\floor{u/j}.
\]
Here \(P\) is a list and \(P_n\) is the rational coefficient from
Section~\ref{sec:interpolation}. For \(u=\floor{168n/d}\) the
contribution of \(D_n\) at \(V_d\) in \eqref{eq:lcm} is
\(f_P(u)-f_M(u)\). From \eqref{eq:weights} the contribution of \(|w_k|\)
at \(V_d\) is nonnegative. Indeed,
\(14n-k=6n+(8n-k)\) and \(7n=k+(7n-k)\), and floors are
superadditive. Also, \(14n-k=7n+(7n-k)\) and
\(8n=k+(8n-k)\) imply that this contribution is at least
\(2\floor{7n/d}-\floor{6n/d}-\floor{8n/d}\). Thus we can use
\[
 g(u)=\max\{0,\ 2\floor{u/24}-\floor{u/28}-\floor{u/21}\}.
\]
If the two lists satisfy
\begin{equation}\label{eq:coverage}
   f_M(u)+1\le f_P(u)+g(u)\qquad (u\in\mathbb Z,\ u\ge21),
\end{equation}
then \(D_nw_k\) is an integer multiple of \(L_{8n}\).
For \(d\le8n\), \eqref{eq:coverage} gives at least one copy of \(V_d\).
For \(d>8n\), \(D_n\) contributes zero, and the weight contributes a
nonnegative number of copies. Consequently \(D_nQ_n,D_nP_n\in\mathbb Z\).

The certificate consists of the lists in Appendix~\ref{app:data}.
Let \(\delta=\sum_{a\in P}1/a-\sum_{b\in M}1/b\). Exact rational
arithmetic gives \(\delta\cdot51680>|P|=78\), so for \(u\ge51680\),
\(f_P(u)-f_M(u)\ge\delta u-|P|>0\). This proves
\eqref{eq:coverage} in the tail. The remaining \(51659\) values
can be evaluated directly as in Appendix~\ref{app:data}. In Lean,
the finite check instead covers them by \(670\) intervals. For each
interval \([\ell,b]\), either \(f_M(b)+1\le f_P(\ell)\), or
\[
  f_M(b)+1+\floor{b/21}+\floor{b/28}
      \le f_P(\ell)+2\floor{\ell/24}.
\]
Each yields \eqref{eq:coverage} throughout the interval by monotonicity. Starting at \(\ell=21\), take the largest \(b<51680\) that satisfies either test, then continue at \(b+1\). This gives \(670\) intervals.

\section{From the forms to the exponent}\label{sec:transfer}
Let
\[
 C=14112\left(\sum_{a\in P}a^{-2}-\sum_{b\in M}b^{-2}\right).
\]
The factorial estimate from Section~\ref{sec:rates} gives
\(\log_\phi D_n\le Cn^2+20|M|n\). To see this, for \(x=168n/j\)
and \(m=\floor{x}\), the upper estimate is
\(\log_\phi F_m!\le m(m-1)/2\le x^2/2\). The lower estimate is
\(\log_\phi F_m!\ge m(m-3)/2\ge x^2/2-5x/2\), using
\(x^2-m^2\le 2x\). Each denominator factor has \(x\le8n\).

Put \(n=4r\), \(A_r=D_n Q_n\), \(B_r=D_n P_n\), and
\(E_r=A_r\xi-B_r\). Define \(a=16(49-C)\) and \(b=80|M|+8\).
The certificate gives \(C<49\), hence \(a>0\). Equations
\eqref{eq:rates} and \eqref{eq:qrate} give
\begin{equation}\label{eq:scaled}
  0<E_r\le\phi^{-ar^2+br+3},\qquad
  |A_r|\le E_r\phi^{1556r^2+2200r}.
\end{equation}
In the second estimate the quotient \(|A_r|/E_r=|Q_n|/R_n\)
removes \(D_n\). The factor \(28r+1\) can be absorbed since
\(\phi^{2008r}\ge (1+1/2)^{2008r}\ge 1+1004r\).

Fix \(w>1556/a\) and set \(t=\log_\phi q\). Choose the least
positive integer \(r\) such that \(t<ar^2-br-8\). Then
\(qE_r<\phi^{-5}<1/2\). As \(q\) grows, \(r\) grows, and minimality
gives \(t\ge a(r-1)^2-b(r-1)-8\) once \(r>1\). Because \(wa>1556\),
it follows that \(wt>1556r^2+2200r\) for all sufficiently large \(q\).
For every \(p\in\mathbb Z\),
\[
  E_r\le |A_r|\left|\xi-\frac pq\right|.
\]
If \(A_rp-qB_r=0\), this holds with equality. Otherwise the nonzero
integer \(A_rp-qB_r\) has absolute value at least \(1\), and the
triangle inequality gives
\(1\le q(E_r+|A_r||\xi-p/q|)\). Since \(2qE_r<1\), this proves the
displayed inequality. Dividing by \(E_r>0\) and applying
\eqref{eq:scaled} yields
\[
  \left|\xi-\frac pq\right|>q^{-w}.
\]
Allowing all integers \(p\) and all sufficiently large \(q\) rules
out a rational value of \(\xi\) by taking multiples of its
denominator. Since the inequality holds for every \(w>1556/a\),
we have \(\ordexp(\xi)\le1556/a\). Exact arithmetic on the certificate gives
\[
  \frac{1556}{16(49-C)}=2.761839124179\ldots<2.761839125.
\]
Taking \(w=2.761839125\) also gives the asserted bound for every
numerator. This proves Theorem~\ref{thm:main}.

\section*{Formalization and acknowledgments}
The accompanying Lean development proves both conclusions of
Theorem~\ref{thm:main}. It verifies the finite comparisons and the
cost in rational arithmetic. The development uses Mathlib's Lagrange
interpolation and Fibonacci theory. Two Lean formalizations of
Erd\H{o}s problem 267 helped identify useful normalizations of the
series \cite{niedzielski,erdos267}. OpenAI's curve-period development
provided a reference for the formulation using infinitely many denominators
\cite{periods}. OpenAI Sol and Astra models assisted substantially with
mathematical development, Lean formalization, manuscript preparation, and
review. Gemini 4 Neon assisted with the historical comparison.

\appendix
\section{The factorial certificate}\label{app:data}
The following Python code uses integers and exact rational arithmetic
to check \eqref{eq:coverage} below the cutoff and to verify the
bounds on \(\delta\), \(C\), and the exponent.
\begin{verbatim}
from fractions import Fraction as Q

P = (
    21, 28, 126, 126, 224, 294, 315, 336, 420, 441, 462,
    462, 560, 560, 693, 700, 714, 756, 798, 798, 819, 896,
    966, 1050, 1071, 1134, 1155, 1197, 1232, 1232, 1302, 1344, 1428,
    1449, 1470, 1540, 1540, 1617, 1722, 1764, 1764, 1785, 1806, 1806,
    1827, 1904, 1904, 1953, 1974, 1995, 2240, 2240, 2331, 2380, 2380,
    2436, 2478, 2478, 2499, 2576, 2576, 2583, 2625, 2646, 2646, 2709,
    2730, 2772, 2772, 2793, 2814, 2814, 2982, 3220, 3360, 3360, 4592,
    4599,
)
M = (
    24, 42, 63, 112, 140, 231, 252, 308, 357, 378, 399,
    448, 476, 525, 588, 630, 644, 672, 735, 812, 861, 882,
    882, 882, 903, 1029, 1120, 1120, 1148, 1239, 1316, 1365, 1386,
    1386, 1386, 1407, 1484, 1533, 1596, 1638, 1652, 1680, 1680, 1743,
    1792, 1869, 1911, 1988, 2037, 2100, 2142, 2205, 2247, 2268, 2310,
    2324, 2373, 2394, 2394, 2394, 2415, 2464, 2464, 2492, 2604, 2688,
    2751, 2800, 2800, 2828, 2877, 2898, 2898, 2898,
)

assert len(P) == 78 and len(M) == 74
assert min(P + M) >= 21

def floor_sum(L, u):
    return sum(u // j for j in L)

for u in range(21, 51680):
    g = max(0, 2*(u // 24) - u // 28 - u // 21)
    assert floor_sum(M, u) + 1 <= floor_sum(P, u) + g

delta = sum(Q(1, j) for j in P) - sum(Q(1, j) for j in M)
assert 51680 * delta > len(P)
C = 14112 * (sum(Q(1, j*j) for j in P)
             - sum(Q(1, j*j) for j in M))
assert C < 49
assert Q(1556) / (16 * (49-C)) < Q(2761839125, 10**9)
\end{verbatim}

\end{document}